\documentclass[11pt,reqno]{amsart}
\usepackage[a4paper,hmargin=29mm,top=29mm,bottom=30mm]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{microtype}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Spectral aperiodic tiles and translational tilings by topological balls},
 pdfauthor={Shiwei Chen},pdfsubject={Periodic tilings, exponential bases and Fuglede's conjecture}}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}
\newtheorem{corollary}{Corollary}
\newtheorem{lemma}{Lemma}[section]
\newtheorem{proposition}[lemma]{Proposition}
\theoremstyle{remark}
\newtheorem*{remark}{Remark}
\newtheorem*{conditional}{Conditional corollary}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathbb T}
\newcommand{\ind}{\mathbf 1}
\newcommand{\tr}{\mathsf T}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:#1}}
\newcommand{\norm}[1]{\lVert #1\rVert}
\DeclareMathOperator{\Int}{int}
\title[Spectral aperiodic tiles and topological balls]{Spectral aperiodic tiles and translational\\
tilings by topological balls}
\author{Shiwei Chen}
\address{Nanjing Tech University, Nanjing 211816, China}
\email{zabc@njtech.edu.cn}
\thanks{ORCID \href{https://orcid.org/0009-0001-2523-700X}{0009-0001-2523-700X}}
\date{December 20, 2026}

\begin{document}
\begin{abstract}
We associate to each finite subset of $\mathbb Z^d$ of size at least two
a rational polyhedral topological ball in $\mathbb R^{d+3}$. The construction
preserves and reflects tileability, existence of a fully periodic tiling,
and spectrality. In particular the periodic tiling conjecture fails for
topological balls. We also construct a single spectral ball which tiles
but has no fully periodic tiling. Its spectrum is periodic. These results
answer Questions 1, 2 and 8 of Greenfeld and Kolountzakis.
We impose no lattice hypothesis on the translations. Closed translates cover
every point with disjoint interiors and may meet on their boundaries.
Open interiors tile almost everywhere with multiplicity one, missing only
a null union of polyhedral boundaries. A disjoint open partition would
contradict connectedness. Our tilings have a unit height period. The
least dimension and the possibility of excluding every nonzero period
remain open here. Finally, two different topological five-balls disprove
the two implications of Fuglede's conjecture.
\end{abstract}
\maketitle

\section{Introduction}\label{sec:intro}

Can a tile have an orthogonal basis of exponentials even though every
way of tiling space with it breaks full periodicity? For a lattice tiling
the dual lattice supplies a spectrum, by Fourier series on the quotient.
The converse with a prescribed lattice spectrum also holds
\cite{Fuglede}. We give a different configuration. A single solid
homeomorphic to a ball has a spectrum consisting of finitely many
cosets of an integer lattice, yet no tiling by the solid admits a
full-rank period lattice.

Throughout, $E\oplus A=G$ in a discrete abelian group means that
each element of $G$ has exactly one representation as $e+a$ with
$e\in E$, $a\in A$. We call $A$ a complement. In $\R^D$ we require
\[
                   \sum_{a\in A}\ind_\Omega(z-a)=1
                      \quad\text{for almost every }z.
\]
All motions are translations. A tiling is \emph{fully periodic} if its translation set is invariant
under a full-rank lattice in Euclidean space or a subgroup of finite
index in the discrete group. A set is \emph{aperiodic} if it tiles
and admits no fully periodic tiling. This convention
allows lower-rank periods. In particular the conjecture at issue asks
for the existence of \emph{some} fully periodic tiling of each tile.

Write $\T=\R/\Z$ and $e(t)=\exp(2\pi i t)$. A spectrum of a finite
$F\subset\Z^d$ is a collection of $|F|$ frequencies in $\T^d$ whose
columns $(e(\lambda\cdot p))_{p\in F}$ are orthogonal. Use characters
in the same way on finite groups. On a bounded set of positive Lebesgue
measure in $\R^D$ we require the exponentials with frequencies in
$\R^D$ to be an orthogonal basis of $L^2$ on the set. We use counting
measure in the finite case. A set admitting a spectrum is called
\emph{spectral}.

\subsection{Results}
A rational polyhedral ball here is a finite union of closed rational
polytopes homeomorphic to a closed Euclidean ball of the ambient
dimension. We use the numbering in the fourth arXiv version of
Greenfeld and Kolountzakis \cite[pp.~18--19]{GK} throughout.

\begin{theorem}[Transfer to a topological ball]\label{thm:ball}
Let $F\subset\Z^d$ be finite, with $n=|F|\ge2$, and put $D=d+3$.
There is an explicit rational polyhedral ball $\Omega_F\subset\R^D$
of volume $n$ such that
\begin{enumerate}
\item[\rm(a)] $\Omega_F$ tiles $\R^D$ by real translations if and only if
$F$ tiles $\Z^d$.
\item[\rm(b)] $\Omega_F$ has a fully periodic translational tiling if and
only if $F$ has a finite-index periodic complement in $\Z^d$.
\item[\rm(c)] $\Omega_F$ is spectral if and only if $F$ is spectral in $\Z^d$.
\end{enumerate}
The interior $\Omega_F^\circ$ is an open topological ball with closure
$\Omega_F$, and the same assertions hold for it. Every tiling in (a)
has the height unit vector $e_h$ as a period of its translation set.
\end{theorem}

The closed translates cover all of $\R^D$ with pairwise disjoint
interiors. Boundaries may meet. The corresponding open translates
are disjoint and cover with multiplicity one outside a locally finite
union of null polyhedral boundaries. A literal partition by disjoint
nonempty open translates of a bounded set is impossible in connected
Euclidean space. We prove these statements, including local finiteness,
in Sections~\ref{sec:glue} and~\ref{sec:rigid}.

\begin{corollary}[Questions 1 and 2]\label{cor:ptc}
The periodic tiling conjecture fails for closed topological balls and
for open topological balls, hence also for simply connected sets.
\end{corollary}
\begin{proof}
Greenfeld and Tao \cite[Corollary~1.6]{GT24} give, in some dimension
$d$, a finite tile $F$ of $\Z^d$ without a finite-index periodic
complement. A singleton always has such a complement. Apply
Theorem~\ref{thm:ball}(a),(b) in dimension $d+3$. Both balls are
contractible.
\end{proof}

\begin{theorem}[A spectral aperiodic ball, Question 8]\label{thm:sim}
From any finite aperiodic tile of $\Z^d$ one can construct a finite
spectral aperiodic tile of $\Z^{d+4}$ and a rational polyhedral
spectral aperiodic ball in $\R^{d+7}$. The same ball in its open
form is spectral and aperiodic. Its spectrum can be chosen periodic
under $\Z^{d+7}$.
\end{theorem}

In particular the answer to Question~8 of \cite[\S5.4]{GK} is yes,
using only \cite[Corollary~1.6]{GT24} for the existence of an
aperiodic input. Spectrality and aperiodicity hold for one and the
same set.

\begin{conditional}[Numerical dimensions]
Assume the three-dimensional discrete assertion of
OpenAI \cite[Theorem~1.1(i)]{OAI}. Then Corollary~\ref{cor:ptc}
holds in dimension $3+3=6$, and Theorem~\ref{thm:sim} gives a
spectral aperiodic ball in dimension $3+7=10$.
\end{conditional}
\begin{proof}
Insert $d=3$ in the two constructions. This is the only use of
the three-dimensional assertion.
\end{proof}

\begin{theorem}[Fuglede's conjecture for five-balls]\label{thm:five}
There are two rational polyhedral topological balls in $\R^5$.
One is spectral and has no translational tiling. The other tiles
fully periodically and has no spectrum. Both statements hold also
for the respective open interiors.
\end{theorem}

Thus ball topology alone forces neither implication in Question~4
of \cite{GK}. For the minimum-dimension questions 6 and 7, five
is an upper bound even with the ball requirement. Five was already
an upper bound for connected examples in Question~6
\cite[Theorem~1.4]{GK}. The least dimensions remain open here.
The period $e_h$ is imposed deliberately in Theorem~\ref{thm:ball}.
Whether one can exclude every nonzero period in every translational
tiling by a ball is a separate open problem for this method.

\subsection{Background and proof strategy}
Bhattacharya \cite{B} proved the periodic tiling conjecture for
$\Z^2$. Greenfeld and Tao \cite{GT20} obtained a structure theorem
for lattice tilings and later treated variants including planar
indicator multi-tilings \cite[Theorem~1.9]{GT25}. Their negative
result in high dimension \cite{GT24} concerns unrestricted finite
tiles. Greenfeld and Kolountzakis \cite[Theorems~1.2, 1.4 and 1.5]{GK}
constructed connected examples for periodic tiling and both directions
of Fuglede's conjecture. Kim \cite[Theorem~2.5]{Kim} gives a simulation
by connected polycubes. Tsiokos \cite[Theorems~1.1--1.2]{Tsiokos}
studies a three-dimensional ball with strong aperiodicity for isometric
copies. The existence of a tiling allowing changes of orientation
does not give existence using translations alone.

Our construction separates three issues.
\begin{enumerate}
\item A moving box visits a list of lifted lattice points. The heights
remove unintended contacts. We describe each closed attachment in
both box charts and compress a collar at every attachment. This
controls the topology at edges and corners.
\item The same heights could create new complements and new frequency
columns. Small opposite facets, in the spirit of the rigid domain
of \cite[Lemma~2.2]{GT24}, force one grid and a period for the
marked cells. For the converse spectral implication we confine the
heights to a thin neighborhood of the attaching plane. This keeps the
closed contacts fixed. An integer rearrangement of each vertical
interval preserves the lifted basis, whereas a quantitative estimate
on all candidate spectra detects nonspectral inputs.
\item To obtain a single spectral aperiodic tile we give a family of
graphs a common spectrum. A few exchanges of labels force a common
complement to ignore an auxiliary finite group. A residue construction
then encodes all the equations in one tile.
\end{enumerate}

For context, Tao \cite{Tao} constructed spectral sets that do not
tile, and Kolountzakis and Matolcsi \cite{KM} constructed tiles without
spectra. The finite-group and common-spectrum methods of
\cite{FMM,KM} are particularly relevant here. We reproduce the two
finite examples of Zhang \cite{Zhang} and use the mask estimate of
Chen \cite{Chen}. Section~\ref{sec:five} gives a direct five-dimensional
argument independent of the aperiodic input and of the encoding in
Section~\ref{sec:encode}. It uses the geometric lemmas from the
proof of Theorem~\ref{thm:ball}.

\section{A family of polyhedral solids}\label{sec:family}

\subsection{Ordering and the hazard of separate heights}
Take
\[
 b=2+\max_{p,q\in F}\norm{p-q}_\infty,\qquad
 Tp=(p_1+bp_2+\cdots+b^{d-1}p_d,p_2,\ldots,p_d).
\]
The matrix is upper triangular with diagonal one and integral
inverse. If two first coordinates agree, reduce their difference
modulo $b$. Its constant coefficient, of absolute value less than
$b$, must be zero. Divide by $b$ and repeat to obtain equality in
every coordinate. Order $p_0,\ldots,p_{n-1}$ by increasing first
coordinate after applying $T$, and set
\begin{equation}\label{eq:order}
 L=4T,\qquad f_i=L(p_i-p_0),\qquad F'=\{f_i:0\le i<n\}.
\end{equation}
Here $f_0=0$, and successive first coordinates increase by at least
four.

Translation and a unimodular map transport complements and periods
bijectively. For the dilation, $G\oplus B=\Z^d$ gives
\[
             4G\oplus(4B+\{0,1,2,3\}^d)=\Z^d
\]
by division with remainder. Conversely, if $4G\oplus C=\Z^d$, the
points of $4\Z^d$ use exactly the centers in $C\cap4\Z^d$. Divide
by four. A finite-index subgroup remains of finite index after
intersection with $4\Z^d$ and rescaling, and periods of $B$ multiply
by four in the forward construction. The corresponding map on
character columns is given by $L^{\tr}$ on frequencies, with a
constant phase from $p_0$. It is onto on $\T^d$ since real
representatives can be lifted by $L^{-\tr}$. Distinct orthogonal
columns cannot coalesce. It follows that $F'$ is spectral if and only if $F$ is.

Use coordinates $(x,t,y,s)$ of dimensions $d,1,1,1$, and write
$X=(x,t)$, $h=d+1$, $D=d+3$. Set
\begin{equation}\label{eq:heights}
 H_0=0,\qquad H_i=4n(n-i)+i\quad(1\le i<n),\qquad
 v_i=(f_i,H_i),\qquad u_i=(v_i,0,0).
\end{equation}
The positive heights decrease in steps of $4n-1$ and are at least
four. For positive, distinct $i,j$, either the first component or
the height of $v_j-v_i$ is at most $-4$.

The height coordinate must be controlled in the tiling argument.
For example, $\{0,1,3\}$ cannot tile $\Z$. Its differences contain
$\pm1,\pm2,\pm3$, so centers are separated by at least four.
Only $N/4+O(1)$ translates can meet an interval of $N$ integers
and they cover at most $3N/4+O(1)$ points. Yet the lifted set
$\{(0,0),(4,25),(12,14)\}$ represents every coset of
$\Z\times3\Z$ exactly once. A height period on the centers will
rule out this spurious complement.

\subsection{Two half-boxes per index}
Put $m=2n-1$ and $Q=[0,1]^h$. On $[0,m]$ define $a_0$ by the
constant value $v_i$ on $[2i,2i+1]$ and by linear interpolation
from $v_i$ to $v_{i+1}$ on $[2i+1,2i+2]$ for $i<n-1$.
We use two sets of parameters.
\begin{itemize}
\item In the \emph{constant-height construction} put
$\tau(y)=my$, $\theta(s)=1$ and $\beta=1$.
\item In the \emph{thin construction}, for a rational $0<w<1/16$, put
\begin{equation}\label{eq:thin}
 \tau(y)=m\frac{(y-1+w)_+}{w},\qquad
 \theta(s)=(1-|s-1/2|/w)_+,\qquad
 \beta=w .
\end{equation}
Here $z_+=\max(z,0)$. We choose $w$ in Section~\ref{sec:reverse}.
\end{itemize}
In both cases $a(y)=a_0(\tau(y))$ for $0\le y\le1$. Define
closed sheets, with $0\le y\le1$ understood, by
\begin{equation}\label{eq:sheets}
\begin{aligned}
 \mathcal L_i:\quad& 0\le s\le1/2, &
 X&\in(f_i,H_i\theta(s))+Q,\\
 \mathcal U_i:\quad& 1/2\le s\le1, &
 X&\in(f_i,H_i\theta(s))+a(y)+Q.
\end{aligned}
\end{equation}
Subtracting the indicated shifts gives box charts with continuous
inverses. Subdivision at all knots of $a$ and $\theta$ presents the
sheets as finite unions of rational polytopes. In the thin construction
the term $H_i\theta(s)$ changes the height away from the seam
$s=1/2$ while leaving the seam itself unchanged. Importantly, the
upper horizontal shift is common to all indices at fixed $y$.

\begin{lemma}[Entire closed contact locus]\label{lem:contact}
The only intersections between distinct sheets are
\begin{equation}\label{eq:tree}
  \mathcal U_i\cap\mathcal L_i\quad(0\le i<n),\qquad
  \mathcal U_0\cap\mathcal L_j\quad(1\le j<n).
\end{equation}
They are pairwise disjoint. In each incident box chart the contact is
a compact convex polytope with nonempty relative interior of dimension
$D-1$ in the seam face. The contact graph is a tree.
\end{lemma}

\begin{proof}
At common $y,s$, distinct sheets on the same side are separated in
the first coordinate, including their endpoints. A lower and an upper
sheet can meet only at $s=1/2$, where $\theta=1$. Their closed unit
cubes meet precisely when
\begin{equation}\label{eq:intersect}
               \norm{a(y)-(v_j-v_i)}_\infty\le1
       \qquad(\mathcal U_i,\mathcal L_j).
\end{equation}
The first coordinate and height of the path are nonnegative.
Equation~\eqref{eq:heights} excludes distinct positive indices, and
$i>0$, $j=0$ fails in the first coordinate. All remaining pairs
meet over an entire constant interval. This proves the list, including
the exclusion of unintended contacts of any codimension. A triple
intersection would require a point common to two same-side sheets. The central vertex
$\mathcal U_0$ is joined to every $\mathcal L_j$, and each other
$\mathcal U_i$ is joined only to $\mathcal L_i$.

For a listed pair write $v_j-v_i=v_\ell$, $z=X-v_j$ and
$d(y)=a(y)-v_\ell$. In the lower chart the complete contact is
\[
               d_p(y)_+\le z_p\le 1-(-d_p(y))_+
                           \qquad(1\le p\le h).
\]
The first-coordinate test confines it to the plateau at $v_\ell$
and its incident ramps. More precisely, in the variable $q=\tau(y)$
the allowable interval is $[2\ell,2\ell+1]$ extended to the left
by $1/\norm{v_{\ell-1}-v_\ell}_\infty$ and to the right by
$1/\norm{v_{\ell+1}-v_\ell}_\infty$ when those neighbors exist.
An endpoint with a zero-width coordinate interval is included.
On the plateau and the two ramps,
\[
 d(y)=(v_{\ell-1}-v_\ell)(2\ell-q)_+
       +(v_{\ell+1}-v_\ell)(q-2\ell-1)_+ ,
\]
with absent terms omitted. The two scalar functions are never both
positive. Thus the positive part in each coordinate is the same sum
with coefficients replaced by their positive parts. The negative
part has the analogous formula. These functions are convex in $y$.
Indeed $\tau$ is affine on each relevant interval for $\ell>0$,
and for $\ell=0$ only the nondecreasing right ramp occurs, even on
the extended initial plateau in \eqref{eq:thin}. The lower bounds
are convex and upper bounds concave, all piecewise affine. The
upper chart replaces $d$ by $-d$ and gives the same conclusion.
An open subinterval of the plateau times the interior of $Q$ supplies
the required dimension.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,x=0.72cm,y=0.72cm]
 \begin{scope}
  \draw[->] (-.35,0)--(5.9,0) node[right] {$q$};
  \draw[->] (0,-.15)--(0,2.95) node[above] {$z$};
  \fill[black!13] (1,0)--(1.5,1)--(4,1)--(3.5,0)--cycle;
  \draw[thick] (.48,0)--(3.5,0)--(4,1)--(4.5,2);
  \draw[thick] (.5,-1)--(1,0)--(1.5,1)--(4.7,1);
  \draw[dashed] (1.5,-.10)--(1.5,1.5) (3.5,-.10)--(3.5,1.5);
  \node[below] at (1.5,-.1) {$2\ell$};
  \node[below] at (3.5,-.1) {$2\ell+1$};
  \node at (2.45,2.25) {one coordinate};
 \end{scope}
 \begin{scope}[xshift=6.8cm]
  \node (u0) at (2.4,2.5) {$\mathcal U_0$};
  \foreach \i in {0,1,2,3} {
    \node (l\i) at (1.6*\i,.8) {$\mathcal L_{\i}$};
    \draw (u0)--(l\i);
  }
  \foreach \i in {1,2,3} {
    \node (u\i) at (1.6*\i,-.75) {$\mathcal U_{\i}$};
    \draw (l\i)--(u\i);
  }
 \end{scope}
\end{tikzpicture}
\caption{A contact in a coordinate increasing across both ramps
(left, with the plateau enlarged) and the full contact tree for
$n=4$ (right). The sloping boundaries contribute genuine parts
of the attaching disk.}\label{fig:contact}
\end{figure}

For comparison, with the three flattened values $0,4,8$ in the first
coordinate and no heights, the difference four occurs twice. The
extra edge $\mathcal U_1\mathcal L_2$ closes a cycle through
$\mathcal L_1,\mathcal U_0$. The heights in \eqref{eq:heights}
remove this edge.

\subsection{Boundary modifications}\label{sec:patches}
Use as the reference center of index $i$ the vector
\[
             c_i=(f_i,H_i\theta(0),0,0).
\]
It equals $u_i$ for constant heights and $(f_i,0,0,0)$ for thin
heights. All local coordinates below are relative to $c_i$. On two
opposite flat faces perpendicular to coordinate $j$ take centers
differing by $e_j$. In tangential coordinates $z$ about these
centers replace the two flat graphs by
\begin{equation}\label{eq:patch}
 X_j=\psi_p(z),\qquad X_j=1+\psi_p(z),\qquad
 \psi_p(z)=\alpha_p(r-\norm{z}_\infty)_+,\quad
 r=\frac1{100n},\quad \alpha_p=\frac{\beta}{10+p}.
\end{equation}
Here $X_j$ denotes the corresponding local coordinate, also when
$j=y$ or $s$. The interior lies above the first graph and below
the second. Pair $p=j$, $1\le j\le D$, occurs in every cell.
Pair $p=D+1$ occurs only at index zero, the \emph{marked} cell.
Their locations are as follows.
\begin{itemize}
\item For $j\ne s$ the ordinary pair lies on the lower sheet at
$s=1/4$, with every other tangential coordinate $1/2$.
\item For $j=s$ the two centers are at $X=(1/2,\ldots,1/2)$ and
$y=1/(2m)$, on the bottom of the lower and the top of the upper
sheet. The entire patch lies above the initial zero plateau.
\item The marked pair is perpendicular to $j=h$, with $s=1/8$
and all other tangential coordinates $1/2$.
\end{itemize}

The collars of tangential radius $r$ and normal depth $2r$ are
disjoint even allowing an outward extension of $r$. Indeed the
centers for different normals have a coordinate gap of at least
$1/8$, as do the two height pairs, and $4r<1/8$. For the $s$ pair,
$2r<1/(2m)$ puts the whole neighborhood strictly within the first
plateau in either construction. The other collars stay below
$s=3/8$. In \eqref{eq:thin} all collars avoid the support of
$\theta$, which is contained in $[7/16,9/16]$. These checks ensure
that every modified face was flat in the specified chart. The normal
interval from the fixed inner endpoint to the old face maps affinely
to the interval with new endpoint. Its length is at least
$2r-\alpha_p r>0$. The maps and their inverses vary continuously,
agree with the identity on the sides, and fix the seam.

Call the union of the two modified sheets at $i$ the cell $c_i+D_i$,
and define
\begin{equation}\label{eq:solid}
                \Omega=\bigcup_{i=0}^{n-1}(c_i+D_i).
\end{equation}
All graphs are rational piecewise affine, so the sets remain finite
unions of closed rational polytopes. Changes to the lower sheets
extend first-coordinate ranges by at most $r$ at either end. The
upper sheets change only on top in the zero plateau, in the $s$
direction. Thus same-side disjointness persists, and no cross contact
changes. Each pair removes a region and adds its unit translate,
up to null sets. Each cell has volume one and $\Omega$ has volume $n$.

\section{Why the closed union is a ball}\label{sec:glue}

We give the gluing argument for the actual closed sets. The tree
alone would give insufficient information about the embeddings of
its attaching sets.

\begin{lemma}[Straightening one face disk]\label{lem:straighten}
Let $B$ be a closed $D$-box and $K$ a compact convex polytope of
dimension $D-1$ contained in a face of $B$. As a pair $(B,K)$ is
homeomorphic to
\[
 \mathcal C=\{(z,t)\in\R^{D-1}\times\R:t\ge0,\ \norm{z}_2+t\le1\},
 \qquad K_*=\{(z,0):\norm{z}_2\le1\}.
\]
This holds when $K$ reaches edges of the face.
\end{lemma}
\begin{proof}
Choose $p$ in the relative interior of $K$ and denote the outward
unit normal of the face by $\nu$. The point $p$ is interior to the
face in its plane. For small $a>0$, $o=p-a\nu$ is interior to $B$.
The boundary of a convex body viewed radially from an interior point
maps homeomorphically onto the unit sphere. Indeed each ray meets
the boundary exactly once, and the direction map is a continuous
bijection from a compact space to a Hausdorff space. The same fact
in the face shows that the radial length $\rho(u)$ of $K$ from $p$
is continuous and strictly positive for unit $u\perp\nu$.

The image of $K$ on the meridian of direction $u$ is precisely
$0\le\varphi\le\varphi_0(u)$, with polar angle measured from $\nu$
and
\[
                 0<\varphi_0(u)=\arctan(\rho(u)/a)<\pi/2.
\]
Map $[0,\varphi_0(u)]$ linearly onto $[0,\pi/2]$ and
$[\varphi_0(u),\pi]$ linearly onto $[\pi/2,\pi]$. Compactness gives
uniform bounds away from the singular endpoints for the break
angles, so the map and inverse extend continuously at the poles.
The resulting homeomorphism sends the face disk onto a hemisphere.
Repeat for the base of $\mathcal C$, using a point on its axis
strictly inside the cone. Compose the boundary maps, identifying
the two hemispheres. Extend along rays by retaining the fraction of
the distance from the chosen interior point to the boundary, mapping
one interior point to the other. This gives the required pair map.
\end{proof}

\begin{lemma}[Attachment along a tree]\label{lem:attach}
Suppose finitely many embedded closed boxes, each given by a
homeomorphic box chart, meet according to a tree. Suppose the
intersections are pairwise disjoint and each nonempty intersection
is a convex full-dimensional face disk in both box charts as in
Lemma~\ref{lem:straighten}. Their union is a closed topological ball.
\end{lemma}
\begin{proof}
Root the tree and add boxes with parents preceding children. Keep
as an induction hypothesis that every unused contact with the
current union lies on its intrinsic boundary. For the first box
this follows from its chart. An incoming box meets the old union
$B'$ only in the disk $K$ corresponding to its parent. Use
Lemma~\ref{lem:straighten} on the incoming box and let
$\iota:\overline{\mathbb B}^{D-1}\to K$ be the resulting
parametrization of the base in $\partial B'$. The image of the
open disk is open in $\partial B'$ by invariance of domain in
boundary charts. Define on $\partial B'$
\[
 b(p)=
 \begin{cases}
  1-\norm{z}_2,&p=\iota(z),\\
  0,&p\notin K.
 \end{cases}
\]
This is continuous by the pasting lemma on $K$ and the closed
complement of the image of the open disk. It vanishes on the rim.

A homeomorphism to a round ball provides an inner collar
$\partial B'\times[-1,0]$, for example by using radial distances
from $1/2$ to $1$. Gluing the cone extends this collar exactly to
$-1\le t\le b(p)$ over $p$. This description and the physical union
both realize the abstract adjunction space. The natural maps from
the latter are continuous bijections from a compact space to Hausdorff
spaces, hence homeomorphisms. Compress each extended interval by
\[
                (p,t)\longmapsto
              (p,R_p(t)),\qquad R_p(t)=-1+\frac{1+t}{1+b(p)}.
\]
The inverse sends the second coordinate $u$ to
$-1+(1+u)(1+b(p))$. Both maps fix the inner endpoint and agree
with the identity elsewhere in the old core. Thus the enlarged
ball is homeomorphic to $B'$. On the old boundary outside $K$
the map is the identity. The lateral cone boundary maps to the old
boundary as well. Unused contacts, including those of the incoming
box, are disjoint from $K$ and retain boundary status. Their
individual box charts remain available for the later attachments.
This proves the induction without a Schoenflies extension.
\end{proof}

Apply the lemma to \eqref{eq:tree}, starting with $\mathcal U_0$,
then adding every lower sheet and finally the remaining upper
sheets. The modified charts fix the attaching regions. The result
is a homeomorphism $g$ of the closed round ball onto $\Omega$.
By invariance of domain $g$ maps the open ball into $\Int\Omega$.
Conversely $g^{-1}$ maps $\Int\Omega$ to an open subset of $\R^D$
contained in the closed round ball, hence into the open ball.
It follows that $\Omega^\circ$ is an open ball and is dense in
$\Omega$. The boundary is contained in finitely many polytope
boundaries and has measure zero. In particular the two versions
give the same $L^2$ space up to canonical identification.

\section{What arbitrary real tilings force}\label{sec:rigid}

\subsection{A common fundamental domain}
Let $D_*$ be the local cell with ordinary pairs only, with no
index-dependent height displacement. Explicitly, its two half-boxes
are $Q$ and $a(y)+Q$ in $X$ at the corresponding $y,s$, modified
as in Section~\ref{sec:patches}. Its integer translates tile.
Before modification, reduce $y,s$ modulo one and then reduce $X$
modulo $\Z^h$ after subtracting the appropriate common shift.
This gives uniqueness off a null set. Each ordinary cut restores
its contribution to the sum of indicators at the neighboring
integer translate.

\begin{lemma}[Integer vertical rearrangement]\label{lem:fiber}
For each $i$ there is a measure-preserving bijection modulo null
sets from $D_*$ to $D_i$ moving each point by an integer multiple
of $e_h$. Consequently, whenever $B+e_h=B$ for a locally finite
set of centers $B$, the assemblies on $B$ using $D_*$ and $D_i$
have equal sums of indicators almost everywhere.
\end{lemma}
\begin{proof}
At $i=0$ use the extra pair, translating just its deleted part
by $e_h$. For positive indices the constant-height cells already
agree with $D_*$ in their local coordinates. In the thin version
the only difference occurs where $|s-1/2|<w$. All ordinary pairs
are outside this region. At almost every fixed $(x,y,s)$ there
the old height fiber is empty or a unit interval $[a,a+1)$, with
$a$ determined by the common shift. The new nonempty interval is
$[a',a'+1)$, with $a'=a+H_i\theta(s)$. Send $t$ to
\[
                     a'+\{t-a'\}=t-\lfloor t-a'\rfloor .
\]
This selects the representative of the same class modulo one,
and the reverse selection gives its inverse. The map is measurable
and piecewise an integer translation, hence preserves measure.
For example, if $a=0$ and $a'=k+\delta$ with $k\in\Z$ and
$0<\delta<1$, then $[0,\delta)$ moves by $k+1$ and $[\delta,1)$
by $k$. Their images partition $[k+\delta,k+1+\delta)$ in reverse
order. In particular no nonintegral phase is needed. Finally
partition $D_*$ according to the integer displacement. For each
part, translation of the centers by that integer multiple of $e_h$
permutes $B$. Summing proves the last assertion.
\end{proof}

\subsection{Determination of the centers}
In any tiling by $\Omega$, split every translate into the $n$ cells
of \eqref{eq:solid}, using the reference centers $c_i$. The open box
\begin{equation}\label{eq:core}
          (1/4,3/4)^{h+1}\times(1/8,3/8)
\end{equation}
is common to every $D_i$. It misses the collars, the upper half
and the thin height displacement. Distinct centers are separated
in sup norm by at least $1/4$, since closer copies of the box
overlap in positive volume. Repetition is also impossible. Thus
the centers form a countable locally finite set $C$. The cells
are uniformly bounded, so their translates are locally finite.
The union of their closed copies is closed and has full measure.
Its complement, being open and null, is empty. Interiors are
pairwise disjoint by the multiplicity-one condition.

This reasoning applies also if we start from open balls. Already
the translates of \eqref{eq:core} at index zero force countability
and local finiteness of the original tiling. We may pass to closures
and then split, because the added boundaries form a null set.
Conversely, removing boundaries in a closed tiling gives the
asserted open tiling.

\begin{lemma}[Forcing unit displacements]\label{lem:force}
One has $C+e_j=C$ for every $j$. The set of marked centers is
invariant under $e_h$.
\end{lemma}
\begin{proof}
In pair $p$ with normal coordinate $j$ use the sloping facet where
$z_b=\norm{z}_\infty$ in \eqref{eq:patch}, with $b=s$ when $j\ne s$
and $b=1$ when $j=s$. Its normal line is
\[
                         \R(e_j+\alpha_p e_b).
\]
Only the two specified opposite facets of a cell carrying this
pair have this normal line. To see this, a new sloping normal
has a unique largest coordinate in absolute value, indicating
$j$. Its smaller signed coordinate records both the slope and
the chosen tangential side. The slopes distinguish even the two
height pairs. Coordinate faces and faces from the common shear,
of normal $e_a-\gamma e_y$ with $a\le h$, cannot match, since
each chosen normal has two nonzero coordinates including $s$.
For the thin construction one must check also
\[
                   e_h-\gamma e_y-\kappa e_s,\qquad
                     |\kappa|=H_i/w>1
\]
when the height varies at a positive index. If $\gamma\ne0$ this
has three components. Otherwise its dominant component is $s$
and its other component is $h$, whereas the selected $s$ facet
uses coordinate $1\ne h$. This accounts for all original boundary
pieces by \eqref{eq:sheets}. Break planes of the graphs introduce
only lower-dimensional edges on those faces.

Let $P$ be the selected closed facet on the low face in local
coordinates. The other one is $P+e_j$. At a relative interior point
of $c+P+e_j$ approach from the exterior. By covering and local
finiteness a different closed cell contains the point. It cannot
contain it in its interior, as this would overlap the first
interior. Faces not coplanar with the given facet and all face
boundaries meet it in surface-null sets. Removing those sets leaves
surface-almost every point on a second, coplanar facet of opposite
orientation, since the same orientation would again give overlap.
The preceding normal test makes that facet a translate of $P$.

All possible other centers lie in $c+e_j+P-P$. The sup diameter of
$P$ is at most $2r$, so two such centers would be at distance at
most $4r<1/4$. Exactly one is therefore possible. Its facet contains
the original up to surface measure zero, hence entirely by closedness
and density. The two full-dimensional polytopes in this plane have
equal area, forcing equality, since a missing relative neighborhood
would have positive area. A bounded nonempty set cannot be invariant
under a nonzero translation. The other center is exactly $c+e_j$.
Interchanging the two faces gives $c-e_j$. This applies to every
ordinary pair and, among marked centers alone, to the extra pair.
\end{proof}

\subsection{One coset and exact descent}
Let $A$ denote the original translation set. We have
$C=A\oplus\{c_i\}$, and the marked centers are exactly $A$ since
$c_0=0$. By Lemma~\ref{lem:force}, $C$ is a union of integer cosets
and $A+e_h=A$. On any one coset each index class $(A+c_i)$
intersected with that coset is itself invariant by $e_h$.
Lemma~\ref{lem:fiber} therefore replaces all cells on the coset
by $D_*$ without changing the sum of indicators. A single coset
already tiles the whole space. No other cell of positive volume
can occur. This argument also proves sufficiency whenever the
centers have this form.

Normalize by a common real translation. Since $u_i-c_i$ is an
integer height vector, $A+u_i=A+c_i$ separately for every $i$.
We have proved the exact criterion
\begin{equation}\label{eq:criterion}
             A\oplus\{u_i:0\le i<n\}=\Z^D,\qquad A+e_h=A .
\end{equation}
In particular the normalization puts $A$ in $\Z^D$. For any
$(y,s)\in\Z^2$ write
$A_{y,s}=\{x:(x,0,y,s)\in A\}$. All integer heights occur over each
such $x$. Thus \eqref{eq:criterion} is equivalent to
\[
             A_{y,s}\oplus F'=\Z^d\qquad((y,s)\in\Z^2).
\]
Indeed the horizontal representation fixes $i$ and the remaining
height is then uniquely determined. Conversely a failure of
existence or uniqueness in a slice would give the same failure
at height zero.

Repeat any complement of $F'$ on all slices to obtain the forward
tiling assertion, preserving full periodicity when present.
Conversely, every period of the nonempty normalized set $A$ belongs
to $\Z^D$, by subtracting two of its points. A full-rank lattice
of periods then contains $q\Z^D$ for some $q\ge1$, for instance by
the adjugate of a basis matrix. Every slice inherits $q\Z^d$.
Undoing \eqref{eq:order} proves Theorem~\ref{thm:ball}(a),(b)
for both constructions, even when the initial period lattice was
oblique and the slice complements varied.

\section{The spectral equivalence}\label{sec:reverse}

\subsection{Lifting a basis}
Suppose $S$ is a spectrum of $F$. Take real representatives, put
$S'=L^{-\tr}S$, and write $\sigma^*=(\sigma,0,0,0)$ for
$\sigma\in S'$. We claim that
\begin{equation}\label{eq:spectrum}
                \{\sigma^*:\sigma\in S'\}+\Z^D
\end{equation}
is a spectrum in both constructions. Identify $L^2(\Omega)$ with
$\C^n\otimes L^2(D_*)$ using the maps in Lemma~\ref{lem:fiber}
followed by the translations $c_i$. Overlaps are null. At frequency
$\sigma^*+b$, $b\in\Z^D$, the vertical rearrangements have phase
one because the height frequency is integral. The exponential
pulls back to
\[
  (e(\sigma\cdot f_i))_{i=0}^{n-1}
             \ \otimes\ e((\sigma^*+b)\cdot z),\qquad z\in D_* .
\]
The first vectors are orthogonal and span $\C^n$ by
\eqref{eq:order}. For each fixed column the second factors are a
modulation of the integer Fourier basis on $D_*$. In detail,
reduction modulo $\Z^D$ is a measure-preserving bijection off null
sets from $D_*$ to $[0,1)^D$, by partition into its intersections
with the integer half-open cubes. It preserves all integer
exponentials. Multiplication by $e(\sigma^*\cdot z)$ is unitary.
Thus a function orthogonal to \eqref{eq:spectrum} has zero
coefficient function in every column. This proves completeness.

\subsection{Finding many frequencies in a small cube}
For a finite integer set $B$ use the mask
$M_B(\xi)=\sum_{p\in B}e(p\cdot\xi)$. We take the Fourier transform
with negative sign in the exponential. The following argument
uses the spectral window method of \cite{KM,Chen} with a strict
reduction of the side length.

\begin{lemma}[A reduced frequency cube]\label{lem:window}
Let $V\subset\R^D$ have volume $n\in\Z_{>0}$ and spectrum $\Sigma$.
If $0<\eta<1$ and $n(1-\eta)^D>n-1$, some translate of
$Q_\eta=[0,1-\eta)^D$ contains at least $n$ members of $\Sigma$.
Suppose in addition that $B\subset\Z^d$ has $n$ points, $d\le D$,
and
\[
 V_*=(B\times\{0\}^{D-d})+[0,1]^D,\qquad
 \norm{\ind_V-\ind_{V_*}}_1\le E .
\]
For any two distinct frequencies in that translate with difference
$\xi$, writing $\xi_x$ for its projection to the first $d$
coordinates, one has
\begin{equation}\label{eq:window}
                |M_B(\xi_x)|\le E/(\eta/2)^D .
\end{equation}
\end{lemma}
\begin{proof}
Each exponential on $V$ has norm $\sqrt n$. Parseval applied to
$e(\zeta\cdot z)$ gives
$\sum_{\lambda\in\Sigma}|\widehat{\ind_V}(\zeta-\lambda)|^2=n^2$.
The spectrum is countable by separability. Integrate on $Q_\eta$,
use Tonelli, and change variables $u=\zeta-\lambda$ to get
\begin{equation}\label{eq:mean}
 \int_{\R^D}\#[\Sigma\cap(Q_\eta-u)]
             \frac{|\widehat{\ind_V}(u)|^2}{n}\,du=n(1-\eta)^D .
\end{equation}
The density integrates to one by Plancherel, so the integer count
must exceed $n-1$ somewhere. For any chosen difference,
$\widehat{\ind_V}(\xi)=0$ by orthogonality. The modulus of the
transform of $\ind_{V_*}$ there is
\[
            |M_B(\xi_x)|\prod_{j=1}^D
                    \frac{|\sin(\pi\xi_j)|}{\pi|\xi_j|}.
\]
Here we used the disjoint cube interiors and the convention of value
one at zero. Each factor is at least $\eta/2$, since
$|\xi_j|\le1-\eta$, $\sin(\pi t)\ge2\min(t,1-t)$ for $0\le t\le1$
by concavity on each half interval, and $\pi<4$. The transform
of the difference of indicators has modulus at most $E$.
\end{proof}

\subsection{A computable separation for finite sets}
It is essential that an arbitrary real spectrum of the solid need
not have the form \eqref{eq:spectrum}. The next lemma gives a
rational choice of thickness without requiring a preliminary
spectrality test. Compactness alone gives a positive gap in the
nonspectral case. We include an elementary elimination argument
so that the size of the perturbation is effective.

\begin{lemma}\label{lem:gap}
For $F\subset\Z^d$ of size $n\ge2$, one can compute a rational
$0<\gamma\le1$ from $F$ such that, if $F$ is nonspectral, every
list $\rho_1,\ldots,\rho_n\in\T^d$ satisfies
\begin{equation}\label{eq:separation}
           \max_{a<b}|M_F(\rho_a-\rho_b)|>\gamma .
\end{equation}
Repetitions in the list are permitted.
\end{lemma}
\begin{proof}
Introduce $nd$ complex variables $z_{aj}$, represented by $N=2nd$
real variables $X_1,\ldots,X_N$. Write
\[
 Z_a(p)=\prod_{j=1}^d z_{aj}^{(p_j)_+}
              \overline{z_{aj}}^{(-p_j)_+},\qquad
 C_{ab}(X)=\sum_{p\in F}Z_a(p)\overline{Z_b(p)} .
\]
Consider the polynomial
\[
 P(X)=\sum_{a,j}(|z_{aj}|^2-1)^2+\sum_{a<b}|C_{ab}(X)|^2 .
\]
This nonnegative real polynomial has integer coefficients.
The first sum tends to infinity with $\norm X_2$, so $P$ attains its
minimum $\mu$ on
$\R^N$. Its zeros are precisely systems of unit complex numbers
encoding $n$ orthogonal columns. Indeed one may write
$z_{aj}=e(\rho_{aj})$ there, and equal columns cannot be orthogonal.
Hence $\mu>0$ when $F$ is nonspectral.

Here is an explicit nonzero integer polynomial having $\mu$ as a
root. Take the least odd integer $q>\deg P$. For $u>0$ minimize
\[
             P(X)+\frac1{(q+1)u}\sum_{j=1}^N X_j^{q+1}
\]
at $X(u)$. The value of $P(X(u))$ tends to $\mu$ as $u\to\infty$,
by comparison with a fixed minimizer of $P$ and nonnegativity of
the perturbation. At $X(u)$ one has the relations
\begin{equation}\label{eq:critical}
                 X_j^q=-u\,\partial_jP(X),\qquad 1\le j\le N .
\end{equation}
List the $q^N$ monomials $b_\alpha=X^\alpha$ with every exponent
less than $q$. For each product $P b_\alpha$, repeatedly replace
a factor $X_j^q$ by the right side of \eqref{eq:critical}, choosing
the least possible $j$ in each monomial. Total degree in $X$
strictly decreases along each replacement, so this terminates.
Write the result as $\sum_\beta R_{\alpha\beta}(u)b_\beta$
with $R_{\alpha\beta}\in\Z[u]$. These identities need only hold
at the critical point. The vector $(b_\alpha(X(u)))_\alpha$ has
constant component one, so $P(X(u))$ is an eigenvalue of $R(u)$.

Expand $\det(TI-R(u))=\sum_{j=0}^J u^j D_j(T)$ with $D_J\ne0$.
The determinant is monic in $T$ and hence nonzero. Substitute
$T=P(X(u))$, divide by $u^J$, and take the limit to obtain
$D_J(\mu)=0$. Let $H$ be the sum of the absolute values of the
coefficients of $D_J$. For $0<\mu<1$, remove any power of $T$ dividing $D_J$.
The remaining constant coefficient has magnitude at least one,
and the remaining positive-degree terms at $\mu$ have total
absolute value at most $H\mu$. Thus any positive $\mu$ is at least
$1/H$, also when $\mu\ge1$.

Set $\gamma=1/(n(1+H))$. If all the moduli in
\eqref{eq:separation} were at most $\gamma$, the unit-circle
substitution would give $\mu\le n(n-1)\gamma^2/2<1/H$. This
contradicts nonspectrality. Every step defining $\gamma$ is finite
integer or rational arithmetic.
\end{proof}

\subsection{Choice of the ball and the converse}
Use the thin construction \eqref{eq:thin} with
\begin{equation}\label{eq:width}
                 \eta=\frac1{4nD},\qquad
                 w=\frac{\gamma(\eta/2)^D}{8n(D+4)} .
\end{equation}
This is rational and less than $1/16$. Take $\Omega_F=\Omega$
from \eqref{eq:solid}. Compare it to
$\Omega_*=(F'\times\{0\}^3)+[0,1]^D$. Before the facet changes
the two sets agree unless $|s-1/2|\le w$ or $y\ge1-w$. These
parts of the unit parameter square have combined area at most
$3w$. At almost every fixed $y,s$ in that square both unmodified
sections have volume $n$ by first-coordinate separation. Thus
the cost in $L^1$ is at most $6nw$. Each cut and addition costs
at most $2\alpha_p r(2r)^{D-1}\le2w$. There are at most $n(D+1)$
pairs. We obtain
\[
         \norm{\ind_{\Omega_F}-\ind_{\Omega_*}}_1
            \le 2n(D+4)w=\tfrac14\gamma(\eta/2)^D .
\]
If $\Omega_F$ is spectral, Bernoulli's inequality gives
$n(1-\eta)^D\ge n-1/4>n-1$. Select $n$ frequencies
$\lambda_a$ by Lemma~\ref{lem:window}. For
$\rho_a=L^{\tr}(\lambda_a)_x\bmod\Z^d$ we have, for every $a<b$,
\[
 |M_F(\rho_a-\rho_b)|
     =|M_{F'}((\lambda_a-\lambda_b)_x)|\le\gamma/4 .
\]
The equality uses \eqref{eq:order} up to a phase. By
Lemma~\ref{lem:gap}, $F$ must be spectral. This finishes the
proof of Theorem~\ref{thm:ball}.

\begin{remark}
The determinant in Lemma~\ref{lem:gap} can be very large. For a
known spectral input the constant-height construction already has
all the conclusions by the forward proof. For a nonspectral input
one can instead supply a direct mask bound. We do this explicitly
in Section~\ref{sec:five}.
\end{remark}

\section{A finite spectral set with no complement}\label{sec:plus}

Both the simultaneous construction and the first five-ball use
the following finite input. We give the data and proof from
Zhang \cite[\S4, Theorem~4.1]{Zhang} to specify every character
and both directions of the group identification.

Write $C_j=\Z/j\Z$, with character $(a,x)\mapsto e(ax/j)$.
Use
\[
 H=C_{12}^2,\qquad K=H\times C_5,\qquad G=C_{60}\times C_{12}.
\]
The maps
\begin{equation}\label{eq:phi}
 \Phi(x,y,t)=(25x+36t,y),\qquad \Phi^*(a,b)=(5a,b,3a)
\end{equation}
are the group isomorphism from $K$ to $G$ and its dual pullback.
Indeed the first coordinate of $\Phi$ reduces to $x$ modulo 12
and $t$ modulo 5. Substitution into the character gives the second
formula. We use standard nonnegative representatives for finite
cyclic coordinates whenever an integer lift is needed.

In $H$ put
\begin{equation}\label{eq:seed}
\begin{aligned}
 (f(0),\ldots,f(11))&=(0,5,0,7,9,2,10,4,7,8,10,10),\\
 E&=\{(f(y),y):y\in C_{12}\},\\
 V_0&=\{(0,j):j\in C_{12}\},\qquad V_1=\{(j,j):j\in C_{12}\},\\
 V_2&=\langle(4,2)\rangle+\{(0,0),(1,2)\}.
\end{aligned}
\end{equation}
For five sets $J_t\subset H$ define
$A(J_0,\ldots,J_4)=\Phi(\bigcup_{t=0}^4 J_t\times\{t\})$.
The order of $(4,2)$ is six and $(1,2)$ is outside its subgroup.
Each of the three sets $V_i$ has size 12.

\begin{lemma}[Zhang]\label{lem:plus}
The set and character labels
\[
 A_+=A(V_0,V_0,V_0,V_2,V_1),\qquad
 \Lambda_+=\{(5f(y)+12r,y):y\in C_{12},\ 0\le r<5\}
\]
form a spectral pair of size 60 in $G$. The set $A_+$ does not tile $G$.
\end{lemma}

\begin{proof}
The set $E$ is a spectrum for $V_0$ and $V_1$ because $y$ and
$f(y)+y$ each run over $C_{12}$. For the latter permutation the
list is $(0,6,2,10,1,7,4,11,3,5,8,9)$. To check $V_2$ on $E$
use this table, obtained by substitution of \eqref{eq:seed}.
\[
\begin{array}{c|cccccc}
 2x+y\bmod6 &0&1&2&3&4&5\\ \hline
 x+2y\bmod12 &0,6&2,8&4,10&0,6&5,11&1,7
\end{array}
\]
For a difference of two labels $j(4,2)+\delta(1,2)$,
$0\le j<6$, $\delta\in\{0,1\}$, unequal $\delta$'s give cancellation
within every column of the table. For equal $\delta$'s and unequal
$j$'s use the complete six-term character sum. The square matrix
thus has orthogonal columns, and transposition gives $E$ as a
spectrum of $V_2$ as well. In the five layers, distinct $E$ labels
give zero separately on each layer. Equal $E$ labels with different
last characters give 12 times a vanishing five-term sum. Hence the
spectrum before $\Phi$ is $E\times C_5$, which pulls back from
$\Lambda_+$ by \eqref{eq:phi}.

For non-tiling, $V_0-V_1=H$ and the differences between levels
$0,1,2$ and level 4 in both orders exhaust $C_5\setminus\{0\}$.
The difference set before $\Phi$ therefore contains every element
with nonzero last coordinate. Distinct centers of a tiling cannot
have such a difference, since it would give a repeated sum. All
centers lie at a single level. After translation their projections
give a common complement $C$ of the three $V_i$ in $H$.

The $V_0$ equation makes $C=\{(x,g(x)):x\in C_{12}\}$. The $V_1$
equation makes $x-g(x)$ a permutation. Consider the surjection
\[
          \pi:H\longrightarrow C_4\times C_6,\qquad
          \pi(x,y)=(x\bmod4,x+y\bmod6).
\]
Its kernel is $\langle(4,2)\rangle$, by inclusion and order.
Disjointness for $V_2$ makes $\pi$ injective on $C$, since $V_2$
contains the kernel. Its two kernel cosets give
$\pi(C)\oplus\{(0,0),(1,3)\}=C_4\times C_6$. Each row of
$\pi(C)$ of fixed first coordinate contains three points. If
$a_j$ counts their even second coordinates in row $j$, counting the
three even sites in each covered row gives
\[
                    a_j+3-a_{j-1}=3 \qquad(j\in C_4).
\]
Thus the total is a multiple of four. But $x+g(x)$ has the parity
of $x-g(x)$, so exactly six entries are even. This contradiction
proves the lemma.
\end{proof}

\section{One spectral tile with no fully periodic tiling}\label{sec:encode}

We prove Theorem~\ref{thm:sim}. First we force an aperiodic
complement by a family of equations with the same spectrum. Then
we encode the equations in one lattice set. The common spectrum
must survive both steps.

\subsection{A family of graphs}
Let $F=\{p_0,\ldots,p_{k-1}\}\subset\Z^d$ be any aperiodic tile.
Here $k\ge2$. Put
\[
\begin{aligned}
 X&=\Z^{d+1},& W&=F\times\{0,\ldots,59\}\subset X,\\
 J&=G\times C_k,& V&=A_+\times C_k\subset J,\qquad n=60k .
\end{aligned}
\]
Both $W$ and $V$ have size $n$. If $B$ complements $F$, then
$B\times60\Z$ complements $W$. Conversely a complement of $W$
periodic under $q\Z^{d+1}$ would give a periodic complement of $F$.
Intersect the tiling with last coordinate zero. Exactly the centers
with last coordinate in $[-59,0]$ contribute there, each contributing
the translate of $F$ by its first $d$ coordinates. Repeated
projections would overlap, and $q\Z^d$ preserves these projections.

The set $V$ has spectrum $S=\Lambda_+\times\widehat{C_k}$ by the
tensor product of character matrices. It has no complement, since
each translate fills its last coordinate. The projection of a
complement to $G$ would be injective and would complement $A_+$.
Moreover $V$ contains zero and a generating triple for $J$ given by
\begin{equation}\label{eq:gens}
           g_1=(0,1,0),\qquad g_2=(49,1,0),\qquad g_3=(0,0,1).
\end{equation}
The second comes from $\Phi(1,1,4)$. Since 49 is a unit modulo 60,
$g_2-g_1$ generates the first factor, and $g_1,g_3$ generate the other two.

For a bijection $\pi:W\to V$ set
$U_\pi=\{(w,\pi(w)):w\in W\}\subset X\times J$.
The spectrum $\{0\}\times S$ works on every graph, since the
character matrix only undergoes a row permutation. One graph
alone can lose aperiodicity. For an enumeration
$A_+=\{a_0,\ldots,a_{59}\}$ the assignment
$(p_i,j)\mapsto(a_j,i)$ is bijective after projecting the graph
to the last $X$ coordinate modulo 60 and the last $J$ coordinate.
The kernel of this projection is a periodic complement regardless
of $F$.

Enumerate $W=\{w_0,\ldots,w_{n-1}\}$. Take an initial bijection and,
for every $i>0$ and $j=1,2,3$, a bijection with $w_0\mapsto0$,
$w_i\mapsto g_j$, together with its mate interchanging those two
images. All unspecified choices can be made in lexicographic order.
There are at most $1+6(n-1)$ graphs.

\begin{lemma}\label{lem:swap}
The common complements of these graphs are precisely $B\times J$
with $W\oplus B=X$.
\end{lemma}
\begin{proof}
Such a product works by unique representation in $X$. Conversely,
let $a$ be the indicator of a common complement. Fix $x\in X$ and
write $b_i(t)=a(x-w_i,t)$ on $J$. Each chosen labeling gives
\[
                  \sum_i b_i(t-\pi(w_i))=1\qquad(t\in J).
\]
Subtract a swapped pair. We get
$(b_i-b_0)(t)=(b_i-b_0)(t-g_j)$ for all three $j$, so $b_i-b_0$
is constant. If $b_0$ takes both binary values, the only constant
that can be added to it while retaining binary values is zero.
All $b_i$ then agree. The displayed equation becomes
$\sum_{v\in V} b_0(t-v)=1$, contradicting the absence of a
complement for $V$. Thus $b_0$ and then all $b_i$ are constant.
Letting $x$ vary shows that $a$ is independent of the $J$ coordinate.
The remaining equation is exactly the one for $W$.
\end{proof}

Two obstructions explain the choice of $V$ and the use of indicators.
A label set with a complement $C$ would allow $X\times C$ for every
graph, even when the label differences generate the group. For
instance $\{0,1,2\}$ generates $C_6$ by differences and tiles with
$\{0,3\}$. Also, the constant fractional weight $1/n$ solves every
equation if the binary requirement is dropped.

\subsection{Three shifts in the kernel}
Write $r=d+4$ and identify $\Z^r=X\times\Z^3$. Reduce the last
three coordinates modulo $(60,12,k)$ to obtain $X\times J$.
Lift every graph using standard representatives. In addition to
these sets take three variants of the initial lift $U_0$, each
moving only a fixed point $u_*$ by one positive kernel generator
$h_j$, respectively 60, 12 and $k$ times the corresponding unit
vector. This use of shifts is related to the quotient construction
of Meyerovitch, Sanadhya and Solomon \cite[Lemma~2.1]{MSS}.

Denote the list by $U_0,\ldots,U_\ell$. There is no collision, since
each graph has distinct $X$ coordinates. All sets have size $n$ and
share a spectrum $S_0\subset\T^r$ obtained from $S$ by dividing
the three labels by $60,12,k$, respectively, and using zeros on $X$.
Indeed the kernel shifts contribute phase one. For any common
complement with indicator $a$, subtraction of each modified
equation from the first gives
\[
              a(z-u_*)=a(z-u_*-h_j)\qquad(z\in\Z^r).
\]
Thus $a$ descends to $X\times J$ and satisfies all graph equations
there. Conversely any solution of those equations pulls back to
one for the entire list. Lemma~\ref{lem:swap} and the slice
argument for $W$ show that a common complement exists but none
is periodic under a finite-index subgroup. Indeed periods $q\Z^r$
would imply periods $qX$ on the complement of $W$.

\subsection{Representatives for several equations}
We adapt the representative and packing arguments of
\cite[\S7, Lemmas~7.1 and 7.4]{OAI} to several exceptional residues,
including the details to separate this step from any assumption on
a particular three-dimensional tile. Compare also the encodings
in \cite[\S\S2--3]{GT24}.

\begin{lemma}\label{lem:grid}
For some $m\ge2$ put $R=\{0,\ldots,m-1\}^r$ and designate $\ell$
distinct exceptional residues in $R$. One can choose representatives
$t_v\equiv v\bmod m$ so that the ordinary representatives
$P=\{t_v:v\text{ ordinary}\}$ satisfy
\begin{equation}\label{eq:grid}
       P-P\supset\{z\in\Z^r:\norm{z}_\infty\le m,\ z\notin m\Z^r\}.
\end{equation}
\end{lemma}
\begin{proof}
Choose $m$ so large that $b=\lfloor m^r/3\rfloor-\ell>0$ and
\[
                      (2m+1)^r(1-(3/25)^r)^b<1 .
\]
This is possible by exponential decay. Put $t_v=v+ma_v$ with
independent $a_v$ uniform in $\{-2,-1,0,1,2\}^r$. For a fixed $z$
on the right of \eqref{eq:grid}, the permutation $v\mapsto v+z$
modulo $m$ has no fixed point. In each cycle of length $j\ge2$
take $\lfloor j/2\rfloor\ge j/3$ disjoint successive pairs. In
all there are at least $\lfloor m^r/3\rfloor$ such pairs. Discard
at most $\ell$ touching exceptional residues. For a remaining pair
$(v,w)$ we need $a_w-a_v=(z-w+v)/m$ to have $t_w-t_v=z$.
The right side is integral with absolute coordinates at most two.
Each required coordinate difference has probability at least $3/25$,
and the pair events are independent by disjointness. The probability
of missing this $z$ is at most $(1-(3/25)^r)^b$. Summing over
at most $(2m+1)^r$ choices proves the claim. The rational test for
$m$ and a finite search in lexicographic order also give a
deterministic choice.
\end{proof}

\subsection{The single tile}
Assign $U_1,\ldots,U_\ell$ to the exceptional residues, one each,
and $U_0$ to all others. Let $j(v)$ be the assigned index and set
\begin{equation}\label{eq:encode}
                 T=\bigsqcup_{v\in R}(t_v+mU_{j(v)}).
\end{equation}
Distinct residues give disjoint sets, so $|T|=nm^r$. If $B$ is
a common complement, reduction modulo $m$ followed by subtraction
of $t_v$ and division by $m$ gives $T\oplus mB=\Z^r$.

Choose representatives of $S_0$ in $[0,1)^r$. A spectrum for $T$ is
\[
                \{(\sigma+b)/m:\sigma\in S_0,\ b\in R\}.
\]
Indeed congruence of two frequencies first forces equality of the
fractional parts $\sigma$, then equality of $b$. When $\sigma$
differs, the sum on each residue vanishes by orthogonality on
$U_{j(v)}$, after extraction of a constant phase. When $\sigma$
agrees and $b\ne b'$, summing gives
$n\sum_{v\in R}e((b-b')\cdot v/m)=0$. There are $nm^r$ frequencies.

\newpage
\begin{proposition}\label{prop:packing}
The set $T$ in \eqref{eq:encode} has no fully periodic complement.
\end{proposition}
\begin{proof}
Suppose $A\oplus T=\Z^r$ with periods $q\Z^r$, taking $q$ divisible
by $m$ by increasing it if necessary. Put $C=A+mU_0$. This sum
is direct, since we can add any one ordinary representative and
use uniqueness in the original tiling. The sum $C+P$ is direct
as well, by the distinct ordinary residues and the same uniqueness.
Thus for different $c,c'\in C$,
\begin{equation}\label{eq:filter}
             \norm{c-c'}_\infty\le m
                    \quad\Longrightarrow\quad c-c'\in m\Z^r,
\end{equation}
since otherwise \eqref{eq:grid} gives a collision in $C+P$.
In particular the integer boxes $c+R$ are disjoint.

They also cover. Modulo $q\Z^r$ we have
\[
         |A\bmod q|=\frac{q^r}{nm^r},\qquad
         |C\bmod q|=n|A\bmod q|=(q/m)^r .
\]
For each count, a coincidence modulo $q$ lifts to an exact
coincidence by shifting one $A$ summand by a period. The same
reasoning for $C$ shows that its disjoint boxes are disjoint
modulo $q$ with one center per class. They occupy all $q^r$ sites,
and periodicity gives coverage in the lattice. This is where the
assumed periodicity of the candidate is used.

On a nearest-neighbor path the centers of successive containing
boxes differ by at most $m$ in sup norm, by subtracting two offsets
in $R$ and adding one unit step. Equality can occur, which is why
\eqref{eq:grid} includes the boundary. By \eqref{eq:filter} all
centers have one residue. Every site in that residue can be covered
only at offset zero, hence $C$ is the entire coset. Since
$mU_0\subset m\Z^r$, $A$ lies in the same coset. Translating $A$
we can write $A=mB'$. Each residue $v$ is then filled by
$t_v+mU_{j(v)}+mB'$ alone. Subtraction and division give
$U_j\oplus B'=\Z^r$ for every $j$, with periods $(q/m)\Z^r$.
This contradicts the kernel and swap argument.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:sim}]
The tile $T\subset\Z^{d+4}$ is spectral by the displayed basis and
aperiodic by Proposition~\ref{prop:packing}. Apply
Theorem~\ref{thm:ball} in dimension $r=d+4$. Formula~\eqref{eq:spectrum}
supplies the periodic spectrum. The constant-height version suffices
as well. The resulting ball and its interior have all the stated
properties in dimension $r+3=d+7$.
\end{proof}

\section{Two five-dimensional counterexamples to Fuglede's conjecture}
\label{sec:five}

This section proves Theorem~\ref{thm:five}. It needs no discrete
aperiodicity theorem. We use the finite data \eqref{eq:phi}--\eqref{eq:seed}
and the corresponding second example of Zhang
\cite[\S\S2--4]{Zhang}. For the reverse implication we include
the quantitative comparison from \cite[\S2]{Chen} and give the
error budget for replacing separated cubes by a ball.

\subsection{A spectral five-ball that does not tile}
With $k=97$, form the planar integer set
\[
          F_+=A_++\{(60j,12l):0\le j,l<k\}.
\]
The sum is direct by reduction modulo $(60,12)$. A spectrum is
\[
 \{(a/60+j/(60k),\ b/12+l/(12k)):
        (a,b)\in\Lambda_+,\ 0\le j,l<k\}.
\]
Indeed distinct offsets give a complete nontrivial geometric sum
on the progression in at least one coordinate. Equal offsets
leave the inner product on $A_+$ from Lemma~\ref{lem:plus}.
The labels are distinct modulo one by multiplication by $60k$
and $12k$ and reduction modulo $k$. The count is $60k^2=564540$.

Here is the boundary count for Zhang's enlargement
\cite[Proposition~2.1 and Corollary~4.5]{Zhang}. Write
$P=[0,60)\times[0,12)$ and $R=[0,60k)\times[0,12k)$, taking
integer points throughout this count. Suppose $F_+\oplus B=\Z^2$.
Call a starting point $z$ spoiled by $b\in B$ if $z+P$ intersects
$b+R$ without being contained in it. With
$\mathbf p=(60,12)$, the spoiled points lie in the translate by
$b$ of the rectangular ring
\[
 \prod_{i=1}^2[-p_i,(k+1)p_i)
                 \ \setminus\ \prod_{i=1}^2[p_i,(k-1)p_i).
\]
Indeed intersection requires the outer bounds, and the inner
rectangle ensures containment. The ring has
$720((k+2)^2-(k-2)^2)=720\cdot8k$ points.

For starts in $[0,N)^2$ the relevant centers lie in a rectangle
of sides $N+O(1)$, with $k$ fixed. Their disjoint translates of
$F_+$ lie in a rectangle enlarged by a further bounded amount.
Hence there are at most $(N+O(1))^2/(60k^2)$ such centers. The
upper limiting fraction of spoiled starts is at most
\[
                         \frac{720\cdot8k}{60k^2}
                              =\frac{96}{97}<1 .
\]
Choose an unspoiled start. Every translate contributing to $z+P$
agrees on it with $b+A_++(60\Z\times12\Z)$, since the entire
rectangle is inside $b+R$ and $F_+$ is the restriction of that
periodic set to $R$. Taking just the contributing centers, these
periodic extensions partition a full residue rectangle. Duplicate
center residues would overlap on it. They therefore give a
complement of $A_+$ in $G$, contradicting Lemma~\ref{lem:plus}.

The constant-height construction of Sections~\ref{sec:family}--%
\ref{sec:reverse} applied to $F_+$ gives the first five-ball.
The character lift supplies a spectrum and the real-translation
criterion \eqref{eq:criterion} excludes every tiling.

\subsection{The finite tile and a mask obstruction}\label{sec:minus}
For the second example keep $H=C_{12}^2$ and $G=C_{60}\times C_{12}$.
Set
\begin{align*}
 B_0&=\{(j,0):j\in C_{12}\},\qquad
 B_1=\{(j,-j):j\in C_{12}\},\\
 B_2&=\{(3c+4a,4a+6b):0\le a<3,\ 0\le b,c<2\},\\
 A_-&=A(B_0,B_2,B_2,B_1,B_1).
\end{align*}
Each $B_i$ complements $E$ in $H$. For $B_0,B_1$ use respectively
the permutations $y$ and $f(y)+y$ in the proof of
Lemma~\ref{lem:plus}. For $B_2$ quotient by
$\langle(4,4),(0,6)\rangle$ using
\[
               (x,y)\mapsto(x\bmod4,y\bmod2,x-y\bmod3).
\]
The kernel is the indicated six-element subgroup, as follows
by solving the three congruences, so the image has size 24.
For the six pairs of last coordinates in lexicographic order
the first coordinates of the image of $E$ are
\[
          \{0,2\},\ \{0,2\},\ \{1,3\},\
          \{0,2\},\ \{1,3\},\ \{0,2\},
\]
each with multiplicity one. Adding $(3,0)$ supplies the two
missing values in each case, and $B_2$ consists of the kernel
and this translate of it. Lifting proves the assertion. In
particular
\begin{equation}\label{eq:finite-tile}
              A_-\oplus\Phi(E\times\{0\})=G .
\end{equation}

\begin{lemma}[Layer mask bound]\label{lem:mask}
Among any twelve character labels of $G$, counted with repetitions,
whose pullbacks by $\Phi^*$ have the same last coordinate, two
different positions have a difference on which the mask of $A_-$
has modulus at least 12.
\end{lemma}
\begin{proof}
At a difference $(u,v,0)$ on $K$ the sum over $A_-$ is
\begin{align*}
 W(u,v)&=12\ind_{u=0}+24\ind_{u=v}\\
 &\quad+2(1+i^u)(1+(-1)^v)
             [1+e((u+v)/3)+e(2(u+v)/3)].
\end{align*}
The last term is twice the mask of $B_2$, obtained by the three
independent sums. The bracketed sum is zero or three. Thus
each nonzero summand has real part at least 12, and vanishing
requires all three masks to vanish. In particular a repeated label
already gives 60.

If every pair vanished, the twelve labels $(u,v)$ would form
a common spectrum of $B_0,B_1,B_2$. Orthogonality on the first
two makes $u$ and $u-v$ both permutations of $C_{12}$. Split
the labels into the six classes
\[
                      (u+v\bmod3,\ v\bmod2).
\]
Within a class the $B_2$ condition requires pairwise differences
of first coordinates to be $2\bmod4$. This gives at most two
labels in each class, hence exactly two, with equal first-coordinate
parity. Let $a,b$ be the numbers of classes with odd first
coordinate among the even and odd $v$ classes, respectively.
The six odd values of $u$ and the six odd values of $u-v$ force
$a+b=3$ and $a+3-b=3$. They imply $2a=3$, a contradiction.
\end{proof}

\subsection{A periodically tiling ball close to separated cubes}
Set
\[
 N=1200,\quad (n_1,n_2)=(60,12),\quad (k_1,k_2)=(20,100),
 \qquad n_jk_j=N ,
\]
and define
\begin{align*}
 P_N&=\{(60j,12l):0\le j<20,\ 0\le l<100\},\\
 F_-&=A_-+P_N,\qquad M=|F_-|=60\cdot2000=120000 .
\end{align*}
Equation~\eqref{eq:finite-tile} gives the complement
$\Phi(E\times\{0\})+N\Z^2$ for $F_-$ in $\Z^2$.
Indeed the representation modulo $(60,12)$ fixes the element of
$A_-$ and the complementary label, and the remaining multiples
of 60 and 12 fix the progression offsets modulo $N$. Let
$F'_-=\{f_0,\ldots,f_{M-1}\}=L(F_--p_0)$ as in \eqref{eq:order}.
For $D=5$ put
\begin{equation}\label{eq:epsilon}
                 \eta=\frac1{4MD},\qquad
                 \epsilon=\frac{(\eta/2)^D}{64M^3}.
\end{equation}

We give a variant without boundary patches. In coordinates
$(x,t,y,s)$ with $x\in\R^2$, use $0\le y\le1$ and the half-boxes
\begin{align*}
 0\le s\le1/2:\quad &x\in f_i+[0,1]^2,\qquad t\in[0,1],\\
 1/2\le s\le1:\quad &x\in f_i+b(y)+[0,1]^2,\quad
                     t\in \ind_{i>0}h(y)+[0,1].
\end{align*}
Take $b=h=0$ up to $1-\epsilon$. On
$[1-\epsilon,1-\epsilon/2]$ keep $b=0$ and raise $h$ linearly to
four. On $[1-\epsilon/2,1]$ keep $h=4$ and let $b$ follow the
plateau and ramp path with values $f_0,\ldots,f_{M-1}$, using
the parameter $(2M-1)(2y-2+\epsilon)/\epsilon$ in $[0,2M-1]$.
Denote the union of these closed sheets by $U$.

All charts are obtained by subtracting the displayed shifts.
Same-side sheets are disjoint by first-coordinate spacing. An
upper sheet of positive index can meet only its corresponding
lower sheet. Before horizontal motion this follows from the
spacing, and during motion the height intervals are disjoint.
In the lower chart its contact has $0\le y\le1-7\epsilon/8$
and $h(y)\le t\le1$, with the full horizontal unit square.
Indeed the rise has slope $8/\epsilon$ and stops contributing
at height one. In the upper chart the interval is
$[0,1-h(y)]$. On this range $h(y)$ is a positive part of an
affine function, giving convex disks in both charts. The upper
sheet of index zero has constant height interval $[0,1]$ and
meets each lower sheet by the calculation in
Lemma~\ref{lem:contact}, with $f_i$ in place of $v_i$ and an
extended initial plateau. Its contact includes the entire
height interval. There are no triple intersections. Thus the
same tree and Lemma~\ref{lem:attach} give a rational polyhedral
closed topological ball with open ball interior.

If $B$ is a fully periodic complement of $F'_-$, then
$B\times\Z^3$ tiles by $U$. Reduce $y,s$ modulo one. For generic
values the horizontal unit squares tile by $B$ after a common
shift, zero on the lower half and $b(y)$ on the upper half.
Each resulting height interval tiles by integer translations
regardless of its initial point. Consequently $|U|=M$. Set
$U_*=(F'_-\times\{0\}^3)+[0,1]^5$. Outside the last strip of
width $\epsilon$ in $y$ the two sets coincide. Each contributes
$M\epsilon$ inside it, so
\begin{equation}\label{eq:strip}
                       \norm{\ind_U-\ind_{U_*}}_1\le2M\epsilon .
\end{equation}

\subsection{Excluding every real spectrum}
If $U$ had a spectrum, the mean in \eqref{eq:mean} would be
$M(1-\eta)^5\ge M-1/4>M-1$. Choose $M$ distinct frequencies in
one translate of $[0,1-\eta)^5$ and keep all their projections
$L^\tr\lambda_x\bmod1$ on $\T^2$ with multiplicities. For every
difference $\xi$ of distinct chosen frequencies, the sinc bound
in Lemma~\ref{lem:window} and \eqref{eq:strip} give
\begin{equation}\label{eq:upper}
      |M_{F_-}(L^\tr\xi_x)|
           \le \frac{2M\epsilon}{(\eta/2)^5}=\frac1{32M^2}.
\end{equation}

Translate the projected list by one vector on $\T^2$ so that for
each resulting $\rho$ and both coordinates $j$,
\[
              \delta\le\{N\rho_j\}\le1-\delta,\qquad
                       \delta=\frac1{4M}.
\]
For each coordinate separately, multiplication by $N$ preserves
normalized Lebesgue measure on the circle. Excluding both endpoint
intervals for each point costs at most $2M\delta=1/2$ in total.
Choose a good shift in each coordinate. All pair differences are
unchanged. For $0\le\rho_j<1$ divide $\lfloor N\rho_j\rfloor$
by $k_j$ to get
\[
       \rho_j=\frac{a_j}{n_j}+\frac{b_j}{N}+r_j,\qquad
       0\le a_j<n_j,\quad 0\le b_j<k_j,\quad
       \delta\le Nr_j\le1-\delta .
\]
There are 2000 pairs $(b_1,b_2)$, so at least 60 positions agree
in both. Among those, at least twelve have equal $3a_1\bmod5$,
the last coordinate under \eqref{eq:phi}. By Lemma~\ref{lem:mask}
some two satisfy
\[
        |M_{A_-}(\tau)|\ge12,\qquad \tau_j=(a_j-a'_j)/n_j .
\]
Their projected difference is $\tau+\Delta$ modulo one with
$\Delta_j=r_j-r'_j$ and $|N\Delta_j|\le1-1/(2M)$.

Center the standard representatives at $c=(59/2,11/2)$. The
integer sum
\[
       \sum_{(x,y)\in A_-}(|2x-59|+|2y-11|)=2192
\]
has successive layer contributions $492,424,412,432,432$ in the
order of the five lists defining $A_-$. Multiplying
$M_{A_-}(\rho)$ by $e(-c\cdot\rho)$ preserves its modulus.
Applying $|e(t)-1|\le2\pi|t|$ term by term to this centered sum
therefore gives
\begin{equation}\label{eq:center}
 |M_{A_-}(\tau+\Delta)|
          \ge12-\frac{8\cdot1096}{1200}=\frac{352}{75}>1 .
\end{equation}
The $j$th progression factor is unchanged by $\tau_j$.
For $z=|N\Delta_j|=0$ its modulus is $k_j$. Otherwise its
modulus is
\[
 \frac{\sin(\pi z)}{\sin(\pi z/k_j)}
       \ge\frac{k_j}{2}\frac{\min(z,1-z)}{z}
       \ge\frac{k_j}{4M}.
\]
The first inequality uses the same chord bound as before and
$\sin(\pi z/k_j)\le\pi z/k_j$. The last uses $0<z\le1-1/(2M)$.
Since $F_-$ is a direct sum, its mask factors. We have found a
pair for which
\[
            |M_{F_-}(\tau+\Delta)|>
                 \frac{20\cdot100}{16M^2}>\frac1{32M^2},
\]
contrary to \eqref{eq:upper}. This proves nonspectrality for
arbitrary real frequencies. Passing to interiors preserves all the
conclusions as in Sections~\ref{sec:glue} and~\ref{sec:rigid}.
This completes the proof of Theorem~\ref{thm:five}.

\section{Scope and finite verification}\label{sec:scope}

The two five-balls have different roles. The first has no tiling
at all and the second has a fully periodic one. Whether a single
five-ball can be spectral and tile aperiodically remains open here.
So do the minimum dimensions for the ball examples, the minima
in Questions~6 and~7, and the broader search for other topological
hypotheses in Question~4. In Theorem~\ref{thm:ball} the forced
period $e_h$ is essential to the descent. The construction leaves
open the stronger problem of excluding all nonzero periods of
all translational tilings by a ball.

The accompanying \texttt{verify\_certificates.py} checks the finite
data using integer arithmetic, rational intervals and reduction
modulo cyclotomic polynomials. It checks the two finite character
matrices and tilings, the parity constraints, the centered sum
in \eqref{eq:center}, and exact coverage of the $1200$ by $1200$
quotient. Small examples test the full closed ramp inequalities,
normal lines, the marker constraint, label exchanges and the
closed-box condition \eqref{eq:grid}. These are reproducible
checks of finite identities and examples. The arbitrary-dimensional
gluing, the classification of real translates, the universal
spectral bounds and the exclusion of full period lattices rely on
the proofs above.

\section*{AI declaration}
Generative language models assisted with the mathematical arguments,
manuscript preparation and verification code.

\end{document}